\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,tikz}
\usepackage[hmargin=2.3cm,vmargin=1.9cm]{geometry}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\fr}[1]{\textit{#1}}
\newcommand{\q}[1]{\guillemotleft\,#1\,\guillemotright}

\newcommand{\gap}[3]{\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/c810c8eec0c18674af79d4cc4e3f679f488f44ac/Grothendieck/Order/#1.lean\#L#2}{\nolinkurl{#3}}}
\newcommand{\gaplin}[1]{\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/c810c8eec0c18674af79d4cc4e3f679f488f44ac/Grothendieck/Order/Folder156_1Linear.lean}{\nolinkurl{#1}}}

\title[Context of \emph{Vers une géométrie des formes}]{Grothendieck's \emph{Vers une géométrie des formes} (1986):\\ the context of an unfinished manuscript}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\email{michel@commutator.io}
\thanks{ORCID 0009-0002-8304-0683.}
\date{2 January 2027}

\begin{document}

\begin{abstract}
Between 5 June and 15 July 1986 Grothendieck wrote nearly seven hundred pages of notes titled \emph{Vers une géométrie des formes (topologiques)}, now folders 156-1 to 156-9 of his fonds at the University of Montpellier. They try to found topology on figures and their incidences instead of points and open sets, and they break off at the start of a tenth chapter. Our thesis is that the project of a tame topology continues in them, with a break in the primitive objects: where the earlier notes choose the admissible subsets of a space of points, those of 1986 start from figures and recover the points from them. The paper places the notes in his work: the axiomatics of a tame topology in folders 120 and 121 (from 1973--1974), the stratified spaces of the early 1980s, the \emph{Esquisse d'un programme} of 1984, and the letters of the summer of 1986, in which he says he means to publish the text. It then explains three results of the first chapter, written on 5--7 June: a segment that can be divided is the same thing as a dense, locally directed partial order; the linear one-dimensional forms are certain partial orders, once a sixth axiom is added; and when no segment can be divided, a form is a graph. The status of each statement is that of the edition's register; where a statement is checked in Lean, what is checked is the edition's reading of it. We then describe the fourth version of the \emph{Analysis situs} (chapter VIII), whose axioms for pieces and refinements give a gluing theorem of sheaf type, proved in Lean, and what the papers of 1987--1999 at the Bibliothèque nationale de France show, or do not show, of the project afterwards. We end with the questions readers ask most often about these notes, and what the sources allow us to answer.
\end{abstract}

\maketitle

\section{Introduction}

The Grothendieck fonds of the University of Montpellier \cite{montpellier} keeps, under the shelfmarks 156-1 to 156-9, nine folders of handwritten notes dated by his own hand from 5 June to 15 July 1986. Their common title is \emph{Vers une géométrie des formes (topologiques)}. No part of them has been published. They are known mostly through four letters of the same summer, which Scharlau and Cruz Morales report \cite{scharlau,cruzmorales}, and through one page reproduced by Scharlau.

Our thesis is the following. The notes of 1986 continue the project of a tame topology that runs through his work from the early 1970s, and break with it on one point: the primitive objects. Folders 120 and 121 keep the spaces $R^n$ and their points, and choose which subsets are admitted; the notes of 1986 take as given the figures and the two gestures of taking a part and cutting more finely, and recover the points at the end. The continuity of the programme does not make the two theories the same.

Three levels must be kept apart throughout: the handwritten page and its reading; the mathematical statement that the edition draws from it; and the proposition that is formalised and checked. A formal check bears on the second level. It says that the statement as reconstructed is proved, and does not by itself certify that the reconstruction is faithful to every wording of the page.

The edition of the fonds in which this paper is written \cite{edition} has transcribed the nine folders, given them a modern reading, and kept a register of their 252 labelled statements. Of these reconstructed statements, 182 are proved in Lean as the reading states them, 36 are proved after a correction, 10 are refuted by a counterexample in Lean, 3 are proved in part and 21 are left out with a reason \cite{register}. The Lean files are in a public repository \cite{gap}. A companion paper studies how he dated, resumed and displaced his working notes across the whole fonds, and reports the consultation of his later papers at the BnF \cite{hua}; the present one takes a single manuscript in that light. The transcriptions are not reproduced here: the rights belong to the holder of the rights, and we quote only a few words at a time. What follows is in our words, with the folder and the page.

The paper has two aims. The first is historical (\S\S\ref{s:weeks}--\ref{s:letters}): to say where these notes come from, how they were written, and what he meant to do with them. The second is mathematical, in two case studies that serve the thesis. Section~\ref{s:three} asks what the axioms on segments allow in dimension one, through three results of the first chapter; \S\ref{s:magasins} asks what the choice of pieces as primitive objects gives for gluing, through the four versions of the \emph{Analysis situs}. Section~\ref{s:questions} answers, as far as the sources allow, the questions that readers of the edition have asked.

\section{Six weeks of June and July 1986}\label{s:weeks}

Table~\ref{tab:cal} gives the nine folders with the dates he wrote on the sheets and their length. The dating is his own, often to the day; the inventory's dates agree with it for the first five folders.

\begin{table}[tb]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Folder & Chapter & Dates (1986) & Pages\\
\midrule
156-1 & I. Segments and \fr{lieux} & 5--7 June & 26\\
156-2 & II. \fr{Failles}, \fr{lieux} and \fr{rives} & 6--7 June & 18\\
156-3 & III. \fr{Tronçons} and cuts & 8--9 June & 40\\
156-4 & IV. \emph{Analysis situs}, first version & 10--14 June & 88\\
156-5 & V. \fr{Algèbre des figures} & 14--18 June & 48\\
156-6 & VI. \emph{Analysis situs}, second version & 18--22 June & 93\\
156-7 & VII. \emph{Analysis situs}, third version & 23--26 June & 113\\
156-8 & VIII. \emph{Analysis situs}, fourth version & 26 June -- 4 July & 126\\
156-9 & IX and IX bis. \fr{Ateliers}, \fr{spatios} & 5--15 July & 139\\
\bottomrule
\end{tabular}
\par\vspace{8pt}
\caption{The nine folders of \emph{Vers une géométrie des formes}. Dates as written on the sheets.}\label{tab:cal}
\end{table}

That is 691 pages in forty-one days, about seventeen a day; on 8 June he wrote twenty. The rhythm is that of the long manuscripts of the same years, but the manner is not that of \emph{Récoltes et semailles}: these are working notes, with statements, proofs, counterexamples and crossings-out, and they address no reader.

\subsection*{Restarts}
He keeps what he abandons. On 5 June he begins the axioms of a one-dimensional form three times in five pages: pages~1--2 are struck through with one long stroke, pages 3--4 give a second attempt, and page~5 a \q{nouvelle mouture} that runs to the end of the folder (156-1, pp.~1--5). Chapters IV, VI, VII and VIII are four successive versions of the same \emph{Analysis situs}, 420 pages in twenty-five days. They do not replace one another: each receives a chapter number, and chapter V, on another subject, sits between the first two. Their axioms change meaning from one version to the next; the register compares them theorem by theorem \cite{register}. Judgements on his own work are short and frequent, such as \q{Faux\,! idiot\,!} on 6 June (156-2, p.~10).

\subsection*{Cross-references}
He reads back while he writes. In chapter V, dated 14 June, two margins send the reader to \q{GF VIII} pages 37 and 44--45 (156-5, pp.~1 and~3). Chapter VIII reached those pages at the end of June, two weeks later. One of the two margins is in another ink. These are notes of rereading, added to earlier chapters as the later ones were written.

\subsection*{The end}
The last folder, 156-9, ends on 15 July at the start of a further chapter, with no conclusion. Nothing in the nine folders says that the work is over.

\section{Before 1986: folders 120 and 121, and the stratified spaces}\label{s:before}

The problem of 1986 is older than 1986. The \emph{Esquisse d'un programme} of 1984 asks for a \q{topologie modérée}, a tame topology: general topology admits spaces no geometer draws, such as a curve filling a square or a dense set with dense complement, and one would rather have a theory in which such objects cannot occur and the finiteness theorems of geometry hold \cite{esquisse}. The fonds keeps several earlier attempts at this programme.

\subsection*{Folder 120 (from 1973)}
Folder 120, \q{Topologie modérée}, dated by the inventory from 1973 onward, has twenty-four pages, a single draft in six numbered sections \cite[120]{edition}. It starts from a set $R$, the line thought of abstractly, and for each $n$ a family of subsets of $R^n$ declared tame. The axioms say only what one may do with them: permute or repeat coordinates, project, cut by a condition, take products. From these rules he builds a category of tame spaces with products and finite limits, and spends most of the folder on gluing: when can two tame spaces be glued along a common part inside some $R^n$? He gives a criterion and two axioms that make it work: every tame subset is a level set of finitely many tame functions, and every tame function on a subset extends to the whole space. The last page, marked \q{À prouver}, is a programme: over a tame base, a tame map should be a product, piece by piece, outside a thin part. The flyleaf carries, in pencil, \q{Autour de l'Éloge}.

Read today, these pages are close to what model theory named, a few years later, o-minimal structures: a structure on $R$ is o-minimal when the definable subsets of $R$ are finite unions of points and intervals, and the definable sets of all $R^n$ then have the finiteness properties he wanted \cite{pillaysteinhorn,vandendries}. The last page of folder 120 is, in that setting, Hardt's triviality theorem \cite{hardt}. Van den Dries's book of 1998 is titled \emph{Tame topology and o-minimal structures}, with the words of the \emph{Esquisse} \cite{vandendries}.

\subsection*{Folder 121 (1974)}
Folder 121, also titled \q{Topologie modérée}, is dated 1974 by the inventory, from a letter we did not find in it. Its seventy-two pages are drafts, not a text, and attack the question from three sides \cite[121]{edition}. Pages 3--23 are set-theoretic: a Boolean algebra of admissible subsets, stable under closure, in which the boundary of an admissible set is thin and boundaries of boundaries cannot be nested indefinitely; he proves that every such figure then has a decomposition into cells, with a coarsest one. Pages 25--51 are geometric: two points have the same singularity if the figure looks the same around both, and grouping points of the same kind should give a canonical decomposition; he conjectures it for a space and for a map. Pages 29--36 are working notes that refer twice to an earlier letter to A'Campo, which is not in the folder, and propose a conjectural construction of the canonical decomposition of a proper map. Pages 53--72 are categorical: instead of saying which subsets are admissible, one says which operations are (products, projections, images), and looks for a few axioms that rebuild everything from the interval $[0,1]$, its points, the mean $(x+y)/2$ and the product $xy$.

These are the objects of stratification theory: decompositions satisfying the frontier condition, topological equisingularity, the canonical stratification of a map, which Thom and Mather had studied and which Hardt's theorem later settled in the semialgebraic case \cite{hardt}. The survey by A'Campo, Ji and Papadopoulos discusses the programme of tame topology as the \emph{Esquisse} states it \cite{acampo}.

\subsection*{1981--1984}
Between these folders and 1986 the fonds and his letters show the programme continuing in other forms \cite{edition}. Folder 150 (December 1981 -- January 1982) \q{unfolds} stratified spaces into tubes that are glued together; folder 151 states a gluing theorem for tubes without proof; folders 80 and 154 study systems of pseudo-lines and their unfolding surface. In letters to Illusie of April 1982 and January 1983 he counts the foundations of tame topology among the roads to motives, and calls the standard dévissage of stratified spaces a task for a tame topology \q{qui reste à développer} \cite{illusie}. On 13 April 1983, according to Scharlau, he suggested to Mebkhout that he work on a \q{geometric topology of forms} \cite[ch.~23]{scharlau}. The \emph{Esquisse} of January 1984 then gives the programme its public form \cite{esquisse}.

\subsection*{What changes in 1986}
Folders 120 and 121 restrict general topology: they keep the line $R$, the spaces $R^n$ and their points, and choose which subsets are admitted. The notes of 1986 take another road. They give up $R$, the spaces $R^n$, and even points as primitive data. The primitive objects are \emph{figures}, pieces of a shape, with two gestures: take a sub-figure, and cut a figure into finer pieces. Points come back at the end, as the \fr{lieux}, figures that no refinement makes finer. This is what the letters of the summer call a topology \q{without points}, and what he distinguishes from the moderate spaces of the \emph{Esquisse}. The language stays that of algebraic geometry, which speaks of specialisation and of constructible parts (156-5, p.~5), and chapter VI compares the pieces of a figure to a generating family of a topos (156-6, p.~1; see \S\ref{ss:topos}).

\section{The letters of the summer of 1986}\label{s:letters}

Four letters of the summer speak of the notes. We know them from Scharlau's biography and from Cruz Morales's study, which quote them \cite{scharlau,cruzmorales}; Cruz Morales thanks Scharlau for the correspondence with Yamashita and Tsuji. We have not seen the letters themselves, and the passages below were checked against these two publications.

\begin{itemize}
\item On 17 June, to Ronald Brown, he says he is working out another approach to \q{topology} and \q{form}, different from topological spaces, from topoi and from the moderate spaces proposed in the \emph{Esquisse} \cite[n.~23]{cruzmorales}.
\item On 4 July, to Tsuji, he writes that for nearly a month he has been working on new foundations of topology, in a spirit very different from that of general topology, that he would like to call geometry of forms or \emph{analysis situs}, and that this may well be \q{le premier texte mathématique que je publierai} since he left in 1970 \cite{cruzmorales}. He meant these pages for publication.
\item On 9 July, to Jun-ichi Yamashita, during chapter IX, he says that for about a month he has been writing foundations of topology that start from \q{figures} rather than from a set of \q{points}. Like the language of topoi, and unlike the theory of moderate spaces foreshadowed in the \emph{Esquisse}, it is a topology \q{without points}; he hopes it will suit finite spaces, which general topology treats poorly. The same letter says that the space-time we live in is presumably finite, and that the mathematical continuum is a \q{convenient fiction}, as Riemann pointed out \cite[ch.~22, \S22.3]{scharlau}. Cruz Morales quotes the continuum passage from a letter to Yamashita that he dates 9 June 1986 \cite[\S4]{cruzmorales}; Scharlau gives 9 July for the letter that contains both passages, and 9 June falls only four days after the first page.
\item On 16 September, again to Yamashita, he speaks of the Poincaré conjecture in relation to his \emph{analysis situs} \cite[n.~24]{cruzmorales}. Cruz Morales quotes from the correspondence a passage in which an announced proof, that of Rourke and Rêgo, which turned out to be wrong, would justify a certain definition of \q{regular figure}, the combinatorial substitute for \q{variety} \cite[\S4]{cruzmorales}.
\end{itemize}

Two things follow. He thought of the notes as a text to be published, the first since 1970; the pages themselves, which restart, contradict themselves and stop, are not ready for print. And in September, two months after the last page, he still thought of their central notion.

\section{Three results of the first chapter}\label{s:three}

The first chapter (156-1, 5--7 June) treats dimension one. The data are a set $\mathcal L$ of \fr{lieux} (places, or points) and a set $S$ of \fr{segments}; each segment $I$ has a set of lieux, written $I$ again, and a pair $\partial I\subset I$ of two distinct lieux, its extremities. The interior is $I^\circ=I\smallsetminus\partial I$. Nothing says that a segment is an interval of the rational or real line: that is what the chapter tries to prove.

\subsection{The axioms}
After two false starts he keeps five axioms (pp.~5--8) and a filtering condition written in the margin of page~6. In our words:
\begin{itemize}
\item[F1] (division) if $\partial I=\{x,y\}$ and $z\in I\smallsetminus\{x\}$, there is exactly one segment $I_{x,z}\subset I$ with extremities $x,z$;
\item[F2] (decomposition) a segment inside a segment with interior lieux has interior lieux; and if $z\in I^\circ$, then $I_{x,z}\cap I_{y,z}=\{z\}$, and every segment inside $I$ with extremity $z$ lies in $I_{x,z}$ or in $I_{y,z}$;
\item[F3] (branches) two segments with a common extremity $x$ either begin with a common piece $I_{x,u}=J_{x,u}$, or have initial pieces that meet only in $x$; and the initial pieces of one segment at $x$ form a decreasing directed family;
\item[F4] (gluing) if $I'\cap I''=\{z\}$ with $z$ a common extremity that is interior to some segment, there is exactly one segment with the two other extremities that contains $I'\cup I''$;
\item[F5] a lieu interior to some segment has exactly two branches.
\end{itemize}
Two segments from $x$ define the same \emph{branch} at $x$ if they begin with a common piece; F3 makes this an equivalence relation. The page asks in F2 that every segment have interior lieux; we follow the modern reading, which asks it only inside a segment that has them, so that graphs remain models (\S\ref{ss:graphs}). F4 does not say that $I=I'\cup I''$, and the page warns against believing it: this is the first sign that a segment need not be totally ordered.

\subsection{A segment is a partial order}
Fix a segment $I$ and one of its extremities $x_0$. For $a,b\in I$ put $a\preccurlyeq b$ if $a=b$, or $a=x_0$, or $a$ lies on the segment $I_{x_0,b}$. This is the order of page~11. To state the result we need two words.

\begin{definition}
A partial order $E$ is \emph{dense} if $a<b$ implies $a<c<b$ for some $c$. It is \emph{locally directed upward} if, whenever $a<b$ and $a<c$, there is $w$ with $a<w\le b$ and $w\le c$; \emph{locally directed downward} is the dual condition.
\end{definition}

\begin{theorem}[156-1, pp.~10--13 and~20]\label{th:segment}
Assume F1 to F5, with F2 as the page states it: every segment has interior lieux. For the order $\preccurlyeq$ defined from $x_0$, the segment $I$ has least element $x_0$ and greatest element the other extremity; the order is dense and locally directed in both directions; and the segments contained in $I$ are exactly the intervals $[a,b]=\{c: a\preccurlyeq c\preccurlyeq b\}$ with $a\prec b$. Conversely, let $E$ be a dense partial order, locally directed in both directions. Take the elements of $E$ as lieux, the intervals $[a,b]$, $a<b$, as segments, with extremities $a$ and $b$. Then F1 to F5 hold, every segment has interior lieux, and the lieux interior to some segment are the elements that are neither maximal nor minimal.
\end{theorem}

With the weaker form of F2, a segment may be a single edge with no interior lieu, whose order has two elements and is not dense. The forward statement then holds for a segment $I$ that has interior lieux, since all its sub-segments then have some. The Lean files use the form of the page; the extension is ours and is not formalised.

\emph{The idea.} Everything rests on F1: the sub-segments from $x_0$ are indexed by their other extremity, and they are nested, $I_{x_0,a}\subset I_{x_0,b}$ when $a\in I_{x_0,b}$; this gives transitivity. Antisymmetry holds because a segment is determined by its set of lieux, a consequence of F1 and F2: if $a\in I_{x_0,b}$ and $b\in I_{x_0,a}$, the two sub-segments have the same lieux, hence the same extremities. Density comes from the hypothesis that every segment has interior lieux, which makes every sub-segment divisible again. Local directedness is exactly the filtering condition of F3: two segments leaving $a$ upward share an initial piece, whose far end is the $w$ of the definition. Finally F4 shows that every interval is a segment: glue $[x_0,a]$ and $[a,b]$ at $a$. For the converse, a segment is determined by its extremities, since the smaller one is the least element of the interval; each axiom then becomes a statement about intervals, and local directedness supplies F3 and F5.

The forward direction uses F1, F2, F4 and the filtering condition only; F3 proper and F5 are not needed. Both directions are proved in Lean (\gap{Folder156_1}{474}{Data.SegModel.biorder}, \gap{Folder156_1}{587}{intervals_axioms}, \gap{Folder156_1}{698}{intervals_segModel}) \cite[1.5]{register}.

\begin{example}[the modern reading]\label{ex:diamond}
The order need not be total. On $\Q^2$ put $p<q$ when $|q_2-p_2|<q_1-p_1$, so that the points above $p$ fill an open right-angled quarter-plane opening to the right. The interval from $(0,0)$ to $(2,0)$ is a square standing on a vertex. It is dense and locally directed (if $p<q$ and $p<q'$, the point $p+(\varepsilon,0)$ works for small $\varepsilon>0$), so by Theorem~\ref{th:segment} it is a segment. The lieux $(1,\tfrac12)$ and $(1,-\tfrac12)$ are interior and not comparable: no segment has them as extremities. Here F4 is visible: if $x_0<z<x_1$, then $[x_0,z]\cup[z,x_1]$ is the set of lieux comparable to~$z$, two smaller squares meeting at $z$, not the whole square (Figure~\ref{fig:diamond}). Lean: \gap{Folder156_1}{850}{Diamond.example_segModel}.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.7]
\fill[gray!12] (0,0)--(1,1)--(2,0)--(1,-1)--cycle;
\fill[gray!40] (0,0)--(0.4,0.4)--(0.8,0)--(0.4,-0.4)--cycle;
\fill[gray!40] (0.8,0)--(1.4,0.6)--(2,0)--(1.4,-0.6)--cycle;
\draw (0,0)--(1,1)--(2,0)--(1,-1)--cycle;
\foreach \p/\l/\a in {(0,0)/x_0/left,(2,0)/x_1/right,(1,0.5)/u/above,(1,-0.5)/v/below,(0.8,0)/z/below}
  \fill \p circle (0.9pt) node[\a,font=\small] {$\l$};
\draw[->,gray] (-0.3,-1.05)--(0.3,-1.05) node[right,font=\scriptsize,black] {order increases};
\end{tikzpicture}
\caption{Example~\ref{ex:diamond}: a segment that is not totally ordered. The lieux $u$ and $v$ are not comparable. The two darker squares are $[x_0,z]$ and $[z,x_1]$, the lieux comparable to $z$.}\label{fig:diamond}
\end{figure}

So F1--F5 describe a one-dimensional shape only through its segments, and a segment may be \q{thick}. The axioms of betweenness of Pasch and Hilbert characterise intervals of a total order; a dense, locally directed order that is not total does not seem to have a name. The chapter does not assume the order total.

\subsection{Orientation, and a counterexample}
Call a model \emph{regular} if every lieu is interior to some segment, and \emph{connected} if any two lieux are joined by a chain of segments. On pages 15--17 he wants to orient a connected regular model: each segment has two extremities and each lieu two branches, and all these two-element sets should be identified with one two-element set of orientations, by the relation generated by \q{the least end of a segment corresponds to the least end of a smaller one} and \q{the origin of a segment corresponds to the branch it defines there}. He calls it immediate that the relation has at most two classes, does not check that it has two, and adds that otherwise \q{il faudrait le mettre en axiome}.

The bound \q{at most two} is proved in Lean, with a proof of the edition, (\gap{Folder156_1Orientation}{449}{classes_le_two}), and the theorem holds for the models of Theorem~\ref{th:segment} coming from a connected order (\gap{Folder156_1Orientation}{585}{theorem16_intervals}). It fails in general. Take the strip $|t|<\tfrac14$ in $\Q^2$ with the order of Example~\ref{ex:diamond}, and identify $(t,y)$ with $(-t,y+1)$, a map that reverses the order. The quotient, a Möbius band with a Lorentzian order (Figure~\ref{fig:moebius}), satisfies F1--F5, is regular and connected, and the two extremities of one segment fall in the same class (\gap{Folder156_1Moebius}{824}{Moebius.not_theorem16}) \cite[1.6]{register}. He was right to be cautious: orientability is an axiom, not a theorem.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.5]
\fill[gray!12] (-0.5,0) rectangle (0.5,2);
\draw (-0.5,0)--(-0.5,2) (0.5,0)--(0.5,2);
\draw[->,thick] (-0.5,0)--(0.5,0); \draw[->,thick] (0.5,2)--(-0.5,2);
\node[below,font=\scriptsize] at (0,0) {$y=0$};
\node[above,font=\scriptsize] at (0,2) {$y=1$};
\draw[|-|] (-0.25,0.35)--(0.25,0.35); \node[right,font=\small] at (0.55,0.35) {$D_0$};
\draw[|-|] (-0.25,1.65)--(0.25,1.65); \node[right,font=\small] at (0.55,1.65) {$D_1=g(D_0)$};
\fill (-0.25,0.35) circle (0.9pt) node[left,font=\scriptsize] {$a$};
\fill (0.25,1.65) circle (0.9pt) node[above,font=\scriptsize] {$g(a)$};
\node[font=\scriptsize,align=center] at (2.9,1) {$g(t,y)=(-t,y+1)$\\ time $t$ runs left to right};
\end{tikzpicture}
\caption{The Möbius model: the strip $|t|<\frac14$ with the cone order, glued by $g$, which reverses the order. Sliding $D_y$ from $y=0$ to $y=1$ keeps each extremity in its class; $g$ then sends the origin $a$ of $D_0$ to the end of $D_1$.}\label{fig:moebius}
\end{figure}

\subsection{Linear forms}\label{ss:linear}
Suppose the model oriented. Write $x\prec y$ if some segment goes from $x$ to $y$. On a circle this relation is not transitive; he calls the model \emph{linear} when it is. For a linear model he claims on pages 18--20 that the order is directed and that the segments are exactly the intervals, under F1--F5. His own example on page~21 shows that this cannot be proved from these axioms, which are local.

\begin{example}[156-1, p.~21]\label{ex:fork}
Take the negative rationals $E_0$ and two copies $E_1,E_2$ of the positive rationals; order each piece as usual and put every element of $E_0$ below every element of $E_1$ and of $E_2$. The resulting order is dense, locally directed, connected, without greatest or least element. By Theorem~\ref{th:segment} it is a regular, connected, oriented, linear model. But an element of $E_1$ and an element of $E_2$ have no common upper bound. The line forks, and no lieu marks the fork, since the fork happens \q{between} lieux (Figure~\ref{fig:fork}).
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.3]
\draw[thick] (-3,0)--(-0.05,0);
\draw[thick] (0.04,0.02)--(2.5,1); \draw[thick] (0.04,-0.02)--(2.5,-1);
\draw[fill=white] (0,0) circle (1.5pt);
\node[below,font=\small] at (-1.8,0) {$E_0$};
\node[right,font=\small] at (2.5,1) {$E_1$}; \node[right,font=\small] at (2.5,-1) {$E_2$};
\fill (-1,0) circle (1pt) node[above,font=\small] {$u$};
\fill (1.6,0.64) circle (1pt) node[above,font=\small] {$v$};
\fill (1.6,-0.64) circle (1pt) node[below,font=\small] {$w$};
\end{tikzpicture}
\caption{Example~\ref{ex:fork}: the fork. The open circle is not a lieu. The segments $[u,v]$ and $[u,w]$ leave $u$ in the same branch, and no segment contains both.}\label{fig:fork}
\end{figure}

On page~22 he adds an axiom that forbids this. In the form of the consequence he draws from it on the same page:
\begin{itemize}
\item[F6] if two segments $I,J$ with a common extremity $x$ define the same branch at $x$, some segment with extremity $x$ contains $I\cup J$.
\end{itemize}
F3 says that the germs of one segment at $x$ form a decreasing directed family; F6 says that the segments leaving $x$ in one branch form an increasing directed family. A model satisfying F1--F6 is a \fr{réseau} (p.~23). With F6, a dense locally directed order gives a réseau exactly when it also satisfies the relative condition: $u<v$ and $u<w$ imply $v,w\le k$ for some $k$, and dually. This completes a \q{V} into a diamond. Then:

\begin{theorem}[156-1, pp.~17--22, with F6]\label{th:linear}
In a regular, connected, oriented and linear réseau, the segments are exactly the intervals $[x,y]$, $x<y$, from $x$ to $y$; the order is dense, locally directed and relatively directed in both directions, and any two lieux have a common strict upper bound and a common strict lower bound. Conversely every nonempty connected order with these properties and without greatest or least element defines such a réseau, and every such réseau, with its orientation, arises in this way from exactly one order on its lieux.
\end{theorem}

\emph{The idea.} A lemma of page~25 does the work: in a réseau, two segments with the same extremities that define the same branch at one of them are equal, because F6 puts both inside one segment from $x$, and F1 allows only one sub-segment with given extremities. If $x<z<y$, glue a segment from $x$ to $z$ and one from $z$ to $y$ by F4; the result goes from $x$ to $y$ and leaves $x$ in the same branch as any segment $I$ from $x$ to $y$, so it equals $I$ and $z\in I$. Hence $I=[x,y]$, and the structure is read off the order. Global directedness then follows from the relative condition along a chain $x=x_0\ge y_0\le x_1\ge\cdots\le x_n=y$: the relation \q{having a common upper bound} is transitive. The converse orients each interval from its least element.

This is the statement of pages 18 and 20 with F6 added; as the page states it, under F1--F5 alone, Example~\ref{ex:fork} refutes it. The theorem as a whole is not formalised. Four of its ingredients are: the fork satisfies F1--F5 and not F6 (\gaplin{Fork.not_F6}); for a dense, locally directed order, F6 holds for the intervals exactly when the relative condition does (\gaplin{intervals_F6_iff}); the lemma of page~25 (\gaplin{Reseau.eq_of_sameBranch}); and the existence of common strict upper bounds (\gaplin{exists_lt_lt_of_relDirUp}). What it says is simple: a one-dimensional, everywhere regular, oriented shape without loops is a partial order, dense and locally directed, in which any two elements have common upper and lower bounds; it need not be total, and may still be thick.

\subsection{Graphs}\label{ss:graphs}
At the other extreme, suppose that no segment has interior lieux. Then F2, F4 and F5, which concern interior or regular lieux, say nothing, F1 says only $I_{x,y}=I$, and F3 and F6 hold because two distinct segments from $x$ meet only in $x$.

\begin{proposition}[156-1, p.~24]\label{pr:graphs}
To give a réseau in which no segment has interior lieux, on a set $\mathcal L$, is to give a set of two-element subsets of $\mathcal L$, that is, a simple graph with vertex set $\mathcal L$. The number of branches at a lieu is its number of edges.
\end{proposition}

Lean proves that a simple graph satisfies the axioms with the weaker F2, that the segments at a lieu correspond to its neighbours, and that conversely the segments of such a model are the edges of a graph (\gaplin{graphData_weakAxioms}, \gaplin{graphDataSegsAtEquiv}, \gaplin{WeakAxioms.graphEquiv}). With F2 as the page states it, every segment has interior lieux and this case is excluded; the proposition needs the weaker form of F2 used above. In the modern reading, a graph with loops or multiple edges also becomes a réseau by replacing each edge with a copy of the rational interval $[0,1]$; its vertices are then the singular lieux, and its regular lieux have two branches. So the réseaux contain both the rational line and the graphs, and the singular lieux of a réseau play the role of vertices. The chapter stops on page~26 in the middle of the case of two segments with the same extremities, as on a circle cut into two arcs.

\subsection{After the first chapter}
The later chapters raise the dimension. Chapter II cuts a band by curves; chapter III, where \q{modéré} becomes a technical term, describes a form by cuts. From chapter IV the primitive objects are figures, with a relation of sub-figure and a relation of refinement. The next section describes the last of the four versions.

\section{From contrées to magasins}\label{s:magasins}

\subsection{Four versions in three weeks}\label{ss:versions}
From chapter IV the notes have a single aim, which the chapter titles call \emph{Analysis situs}: to describe a shape by its pieces and by two gestures on them, taking a part and cutting more finely, without points. The aim does not change; what changes is the choice of primitive data, and he changes it several times. The versions differ less in their results than in what they take as given.

\emph{Chapter IV, the contrée} (156-4, 10--14 June, 88 pages). A map cuts a country into regions, and can be redrawn more finely without changing the territory; the object he axiomatises is named after a country, a \fr{contrée}. He starts from a space cut into strata, a \fr{figure}, and distinguishes a sub-figure (keep some pieces), a subdivision (cut again, same territory) and their composite, refinement. The framework is restarted within the chapter, after \q{On reprend tout !} on page~24, a \q{nouveau départ} on page~45, and a fourth version of the contrée from page~52. Each time an example, the pseudo-discs of pages 31 and 44, shows that the notion taken as primitive cannot carry the others. He writes down the method on 12 June: fix a geometric vocabulary first, note the axioms on the way, and axiomatise later.

\emph{Chapter V, algebra of figures} (156-5, 14--18 June). He builds the poorest model of these axioms: a figure is a family of subsets of a set, each point lying in a smallest piece, each piece having a non-empty interior. On 18 June (pp.~36--40) he sees that such a family is a topology in which every union of closed sets is closed, an Alexandrov topology, whose pieces are the closures of points. Sub-figure, refinement and subdivision become closed subspace, continuous inclusion and finer topology; extending a subdivision of one piece to the whole figure becomes gluing two topologies along a closed part. The last pages correct a characterisation three times, by a three-point counterexample (pp.~41--48).

\emph{Chapter VI, the atelier} (156-6, 18--22 June, 93 pages). The second \emph{Analysis situs} takes as data three sets, the \fr{lieux}, the pieces (\fr{multistrates}) and the figures, with the relations of sub-figure and refinement; the structure is an \fr{atelier}, or algebra of figures. The guiding notion is the shadow of a figure, the set of lieux it covers. Among several choices of primitive relations he keeps the one that is technically simplest (p.~13), and his axioms include a gluing axiom for refinements given piece by piece.

\emph{Chapter VII, supports and disjointness} (156-7, 23--26 June, 113 pages). The third version sorts the dozen axioms of chapter VI and asks from how little the atelier can be rebuilt. The answer changes several times: pieces and compatibility, then disjointness of lieux alone, then a notion of support, what a figure occupies, defined from disjointness by taking twice the set of what is disjoint. An axiom asking every piece to have an interior lieu is recognised as bringing in actual infinity. A general lemma on supports is refuted by a graph with four vertices (p.~98, \q{Rideau\ldots}). Pages 72 to 80 ask when the lieux can be realised as points of a set. The chapter ends by starting again with a new primitive relation, interior disjointness.

\emph{Chapter VIII, the magasin} (156-8, 26 June -- 4 July). On page~30 he lists the choices of basic data since page~52 of chapter IV: figures with two orders; figures with sub-figure and refinement; pieces with a compatibility relation, a \q{retour vers les origines}; pieces with interior disjointness, which removed the tangle of axioms of compatibility; and at last pieces with face, interior incidence and interior disjointness, greeted as \q{l'épanouissement intégral}. The rest of this section describes that structure. We follow the axioms of page~7, where refinement is primitive; the register treats both forms \cite[ch.~VIII]{register}.

\subsection{Pieces and three relations}
Think of the closed cells of a polyhedron: vertices, edges, triangles. Between two pieces $X,Y$ he considers three relations: $X\le Y$, $X$ is a face of $Y$; $X\ll Y$, $X$ lies in $Y$ (a small segment drawn inside a triangle lies in it without being a face); and $X\mathbin{|\circ|}Y$, the interiors of $X$ and $Y$ do not meet. Say that $X$ lies in the interior of $Y$, written $X\mathrel{\mathring{\ll}}Y$, if $X\ll Y$ and no proper face of $Y$ contains $X$.

\begin{definition}[156-8, p.~7]
A \emph{magasin} is a set $\mathcal M$ with three relations $\le$, $\ll$, $\mathbin{|\circ|}$ such that:
\begin{itemize}
\item[Mag 1] $\le$ and $\ll$ are orders, and $X\le Y$ implies $X\ll Y$;
\item[Mag 2] if $X\ll Y$, the faces $Z\le Y$ with $X\ll Z$ have a least element (the face in whose interior $X$ lies);
\item[Mag 3] $\mathbin{|\circ|}$ is symmetric and irreflexive, and if $X\mathbin{|\circ|}Y$, $X'\mathrel{\mathring{\ll}}X$ and $Y'\mathrel{\mathring{\ll}}Y$, then $X'\mathbin{|\circ|}Y'$;
\item[Mag 4] two distinct faces of one piece are interiorly disjoint.
\end{itemize}
\end{definition}

Two pieces are \emph{compatible} if every face of one that is not a face of the other is interiorly disjoint from every face of the other that is not a face of the first: they may share faces, and otherwise do not overlap. A \emph{figure} is a set of pieces closed under faces and pairwise compatible, a subcomplex. For figures, $G\ll F$ means that every piece of $G$ lies in a piece of $F$: $G$ is a \emph{refinement} of $F$. Write $\mathrm{Raff}(F)$ for the set of refinements of $F$.

\begin{example}[156-8, pp.~89--91]\label{ex:line}
Let $L$ be an ordered set. The pieces are the points $P_x$, $x\in L$, and the intervals $S_{a,b}$, $a<b$; the faces of $S_{a,b}$ are $P_a$ and $P_b$; $P_x\ll S_{a,b}$ when $a\le x\le b$, and $S_{a,b}\ll S_{a',b'}$ when $a'\le a<b\le b'$. For $L=\Q$ this is the line cut into segments, and a refinement of a figure is a subdivision (Figure~\ref{fig:refine}). The edition checks the axioms on finite models, not for this magasin in general \cite{register}.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.5]
\draw[thick] (0,0.6)--(4,0.6); \foreach \x/\l in {0/0,4/2} \fill (\x,0.6) circle (1.3pt) node[above,font=\small] {$P_{\l}$};
\node[above,font=\small] at (2,0.6) {$S_{0,2}$}; \node[left,font=\small] at (-0.4,0.6) {$F$};
\draw[thick] (0,0)--(4,0); \foreach \x/\l in {0/0,1.6/1,4/2} \fill (\x,0) circle (1.3pt) node[below,font=\small] {$P_{\l}$};
\node[below,font=\small] at (0.8,0) {$S_{0,1}$}; \node[below,font=\small] at (2.8,0) {$S_{1,2}$}; \node[left,font=\small] at (-0.4,0) {$G$};
\end{tikzpicture}
\caption{In the magasin of $\Q$ (Example~\ref{ex:line}), the figure $G=\{P_0,P_1,P_2,S_{0,1},S_{1,2}\}$ refines $F=\{P_0,P_2,S_{0,2}\}$. The point $P_1$ lies in the interior of $S_{0,2}$; it is not a face of it.}\label{fig:refine}
\end{figure}

\subsection{Restriction and gluing}
If $G\ll F$ and $F'\subset F$ is a sub-figure, the restriction $G|F'$ is the set of pieces of $G$ that lie in some piece of $F'$. It is a figure refining $F'$, and it is the largest figure below both $F'$ and $G$ (156-8, p.~11), which is why the page also writes it $\mathrm{Inf}^{\ll}(F',G)$; the Lean proof shows that it is an infimum among all figures \cite[8.7]{register}.

\begin{theorem}[156-8, p.~12, Proposition~4]\label{th:glue}
Let $F$ be a figure that is the union of sub-figures $F_i$. A refinement of $F$ is determined by its restrictions to the $F_i$; and refinements $G_i\ll F_i$ whose restrictions to the $F_i\cap F_j$ agree glue to a refinement $G=\bigcup_i G_i$ of $F$ with $G|F_i=G_i$. In other words, the diagram
\[
\mathrm{Raff}(F)\longrightarrow\prod_i\mathrm{Raff}(F_i)\rightrightarrows\prod_{i,j}\mathrm{Raff}(F_i\cap F_j)
\]
is exact.
\end{theorem}

\emph{The idea.} A refinement is the union of its restrictions, which gives uniqueness. For gluing, the only point is that $\bigcup G_i$ is again a figure. Take pieces $Y_1\in G_i$ and $Y_2\in G_j$; by Mag 2 each lies in the interior of a piece $X_1$, $X_2$ of $F$. If $X_1\ne X_2$, they are distinct compatible pieces of one figure, so their interiors are disjoint, and Mag 3 separates $Y_1$ from $Y_2$. If $X_1=X_2$, this piece lies in $F_i\cap F_j$, where $G_i$ and $G_j$ agree, so $Y_2\in G_i$, and $G_i$ is a figure. The page gives no proof; this one is the edition's, and it uses Mag 1 to Mag 4 only (\gap{Folder156_8Figures}{397}{raff_glue}) \cite[8.8]{register}. A corollary on the same page takes for the $F_i$ the faces of the pieces of $F$: a refinement of $F$ is the same thing as a refinement of each piece, compatible on common faces, which is how one subdivides a complex cell by cell.

Theorem~\ref{th:glue} has the shape of the sheaf condition of topos theory, transported from open sets to figures: $F\mapsto\mathrm{Raff}(F)$ behaves like a sheaf on the figures of a magasin. The contrast with folder 120 is instructive. There, gluing two tame spaces was the main difficulty, because the result had to be placed inside some $R^n$. Here there is no ambient space, and the gluing of refinements follows from four axioms. The two statements are not the same, but the contrast shows what the change of primitive notions buys.

The chapter is not free of slips. A marginal equivalence on page~9 holds in one direction only, a corollary on page~10 holds with $\ll$ and not with $\mathring{\ll}$, and his own computation on page~102 of a support in the magasin of a three-element order, marked \q{Canular} in the margin, is wrong; all three are settled in Lean by small finite models \cite[ch.~VIII]{register}. The last chapters define the support of a set of strata by double negation, what is disjoint from everything disjoint from it; the supports form a structure he calls a \fr{spatios}. A characterisation of a class of his \fr{ateliers} (chapter VI onward) has been announced by Alderliefste \cite{alderliefste}.

\subsection{Figures and topoi}\label{ss:topos}
Topoi are present in the notes, always as a comparison. We list the places, and separate what the pages say from our reading.

On 18 June, the first paragraph of chapter VI says that the chosen pieces play a role somewhat like a family of open sets generating a topology, or a generating family of a topos (156-6, p.~1). In the language of SGA~4 this is a site: a topos is determined by any generating family with the induced topology (the comparison lemma). The pieces of a figure would then be a site for the shape. This gloss is ours; the page says only \q{un peu}.

The same day, in chapter V (156-5, pp.~36--40), a figure becomes an Alexandrov topology on the set of its points. The sheaves on such a space are the presheaves on its ordered set of pieces, so the topos of a figure is a presheaf topos on its poset of strata, and a sub-figure is a closed part, the setting of the gluing (\fr{recollement}) of SGA~4. He uses the word for topologies, not for topoi; the translation is ours.

Chapter VI compares the quasi-morphisms between ateliers built on ordered sets with the morphisms of topoi $\mathrm{Top}(I)\to\mathrm{Top}(I')$, and speaks of sober spaces and of the sobrification, notions of SGA~4 (156-6, p.~49). The page is heavily reworked and many words are illegible; the reading gives the exact statement as a known correspondence of order theory, under our responsibility.

The gluing axiom of chapter VI and Proposition~4 of chapter VIII (Theorem~\ref{th:glue}) have the form of the sheaf condition, for refinements instead of sections.

Pages 72 to 80 of chapter VII ask when an atelier can be realised by sets of points, and whether uniquely. The analogy with the points of a topos, and with the question whether a topos has enough of them, is ours.

Two features of the notes keep them apart from topos theory. First, refinement is the heart of the matter. Subdividing a figure changes its poset of pieces, and with it the topos of the corresponding Alexandrov space, while the shape is meant to stay the same. The topos attached to the poset of pieces therefore does not give, by this construction alone, the invariant of shape sought under subdivision. Homotopy theory offers one: McCord showed that a finite space has the weak homotopy type of the order complex of its poset \cite{mccord}. The notes do not go that way. Second, his supports in chapter VII are defined by taking twice the disjoint, as the double negation takes twice the complement. The comparison stops there, and this can be stated exactly.

\begin{proposition}\label{pr:supports}
On the path $A'-A-B-B'$, with disjointness read as adjacency, the supports, that is the sets $S$ with $S=\complement\complement S$, ordered by inclusion, are not order-isomorphic to the elements fixed by double negation in any Heyting algebra.
\end{proposition}

This is the graph of page~98, where he refutes the lemma of page~97. The supports $\{A\}$, $\{B\}$ and $\complement\{A\}=\{A',B\}$ show that the lattice of supports is not distributive, whereas the elements fixed by double negation always form a Boolean algebra. So the supports are not the double-negation closed parts of a locale, nor the $\neg\neg$-closed subobjects of an object of a topos. The proposition and its proof are the edition's, checked in Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/c810c8eec0c18674af79d4cc4e3f679f488f44ac/Grothendieck/Order/Folder156_7Regular.lean}{\texttt{not\_regular}}).

Hessler's recent comparison of region-based geometry with Grothendieck topologies \cite{hessler} helps to say where the difference lies. There two regions are disjoint when they have no common part, so that disjointness is read off the order, and the sets of regions fixed by double negation form a complete Boolean algebra \cite[\S4.2]{hessler}. In chapter VII disjointness is a relation given on its own, and distributivity can fail.

So topoi were a model he kept in view, and finite figures are spaces whose topoi are well understood; but the notes do not build on SGA~4. They ask for the combinatorics of pieces under refinement.

\section{After 1986: the papers at the BnF}\label{s:bnf}

The papers of his last years entered the Bibliothèque nationale de France in 2023 as NAF~29093: forty-three boxes, from 1987 to 1999, digitised but consultable only on site \cite{bnf}; the companion paper describes them at more length \cite{hua}. We consulted ten of them, several in part, in five sessions from 23 October to 18 November 2026; the other thirty-three were not seen. What follows holds only for the sheets read.

None of them returns to the lieux, segments and figures of 1986. The only volume the inventory presents as mathematical, the \emph{Géométrie élémentaire schématique} of August--October 1992 (box~3), is algebraic geometry in the language of EGA: quadratic forms, discriminants and quadrics over a base. The physics of the 1990s is another matter, because the letter of 9 July 1986 had tied the search for a topology of finite spaces to a finite space-time. Yet the axiomatics of \q{espace cosmique} of October 1993 (box~14, \emph{Esprit et Matière}, section~B) is set in a continuous, Riemannian frame, and its neighbouring sections compute with Maxwell's equations, the Lorentz quadratic form and a Ricci curvature; box~15 is of the same kind. The finite, combinatorial space the letter hoped for does not appear there.

A combinatorial text does appear in June 1996: \q{Notions de géographie combinatoire}, carefully written, on finite \fr{forestiers} sets whose elements play the role of geographical sectors, nested along a forest whose minimal elements are localities, each sector having as inhabitants those of the localities it contains. The vocabulary is close to that of 1986, where the object of chapter IV is called a \fr{contrée} from its first page (156-4, p.~1). The notion is different: a forest of nested sectors, with no segments, no refinement and no gluing, and the words of 1986 do not occur in the sheets read. Whether any of the thirty-three unseen boxes takes up the notes of 1986 is open.

\section{Questions readers ask}\label{s:questions}

\subsection*{Why does it stop?}
We do not know. The last folder ends on 15 July 1986 at the start of a new chapter. The letter of 16 September still speaks of regular figures. Scharlau judges the notes tentative, and a readable text hard to draw from them \cite[\S22.3]{scharlau}. From 1987 his writing turns to \emph{La Clef des songes} and to the reflections now at the BnF, and the boxes we read do not come back to the notes (\S\ref{s:bnf}). We have found no statement of his on why they stop, and we do not guess.

\subsection*{Is it pointless topology in the sense of locales?}
Not in the usual sense. Locales replace a space by its lattice of open sets \cite{johnstone}; here the primitive objects are pieces of a shape and the operations of taking a sub-piece and refining, and finiteness is part of the intent. Both derive the points instead of taking them as given. A closer comparison is the geometry of regions of Whitehead, de~Laguna and Tarski, which takes as primitive the regions, the relation of part to whole and a relation of contact; Hessler reviews it together with the topologies of Grothendieck, and argues that regions and their order do not determine a space until one says which families of parts make up a region \cite{hessler}. The notes of 1986 also add relations to the order of their pieces, refinement and interior disjointness. The comparison is ours: Hessler does not discuss these notes, and we found no mention of Whitehead in our transcriptions of them. The comparison of pieces with a generating family of a topos (156-6, p.~1) shows that he had topoi in mind; \S\ref{ss:topos} says how far the comparison goes.

\subsection*{Is the mathematics correct?}
We can answer only for the statements that the edition has reconstructed, not for the manuscript as a whole. The first chapter shows the range: Theorem~\ref{th:segment} is right as he states it; Theorem~\ref{th:linear} needs the axiom F6 that he added himself two pages later; the orientation theorem is false, as he half suspected. Over the nine folders, 10 of the 252 statements are refuted in Lean and 36 are proved after a correction \cite{register}. These are first drafts.

\subsection*{Has anyone continued it?}
Cruz Morales has studied the project from the letters, historically and philosophically; he calls the study of the manuscript a work in progress and ends by calling for a dialogue, mathematical, physical and philosophical \cite{cruzmorales}. Several later theories meet its ideas without continuing it: finite and finitary models of space \cite{sorkin}, posets and regular CW complexes \cite{bjorner}, the o-minimal structures for the earlier programme.

\subsection*{What about the finite space-time?}
The letter of 9 July treats the continuum as a convenient fiction and space-time as presumably finite, and hopes that the new language will suit finite spaces \cite{scharlau}. The notes take no position on physics, but their structures do not need the real numbers, and finite models are allowed. This fits the letter; it does not prove a link. Seven years later, in the boxes we read at the BnF, his physics is written in the continuum (\S\ref{s:bnf}).

\subsection*{Where can one read it?}
The facsimiles are on the site of the University of Montpellier \cite{montpellier}. The edition keeps a register of the labelled statements, with their pages and status \cite{register}; the Lean files are public \cite{gap}. The transcriptions are not reproduced here; the rights belong to the holder of the rights.

\section{Limits}

The letters are known at second hand, through \cite{scharlau} and \cite{cruzmorales}. The transcriptions of the notes are machine readings, not checked throughout by a person; the statements above were read against the pages only where the register says so. Theorem~\ref{th:linear} is formalised only in part, as said after its proof. The Lean files cited for it, for Proposition~\ref{pr:graphs} and for Proposition~\ref{pr:supports} are later than the register, whose counts do not include them. The dates of folders 120 and 121 are those of the inventory, and the letter of 1974 attached to folder 121 was not found in it. We make no claim of priority: that a notion \q{does not seem to have a name} means only that we did not find one in the sources we searched.

\subsection*{Use of AI}
This paper was drafted with Claude (Anthropic), from the edition's transcriptions, modern readings and register, which were themselves produced with Claude and checked in Lean where stated. The author has checked and understood some parts of the paper, but not all, and is responsible for it.

\end{document}